\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newif\ifUseHyperref
\IfFileExists{infwarerr.sty}{\UseHyperreftrue}{\UseHyperreffalse}
\ifUseHyperref
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Better than Random: Cubic Graphs with Improved Diameter},
 pdfauthor={Ethan M. Harper},pdfsubject={Cyclic lifts and the cubic degree-diameter problem}}
\else
\ifdefined\pdfstartlink
\newcommand{\href}[2]{\leavevmode\pdfstartlink attr{/Border [0 0 0]}
 user{/Subtype /Link /A << /S /URI /URI (#1) >>}#2\pdfendlink}
\else
\newcommand{\href}[2]{#2}
\fi
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Better than Random:\\[4pt] Cubic Graphs with Improved Diameter\par}
\vspace{12pt}
{\large Ethan M. Harper\par}
\href{mailto:ethanmh5@illinois.edu}{\texttt{ethanmh5@illinois.edu}}
\end{center}
\begin{quote}\small
\textit{Discovery credit.} The proof was discovered by GPT-6.3 Astra, continuing an extensive brainstorming session with Claude.
\end{quote}

\begin{abstract}
For each fixed rational $\lambda\in(1,2)$ and all sufficiently large integers $D$, we construct a simple cubic graph of diameter at most $D$ and order
$n=(3/\lambda+o(1))2^D/(D\ln 2)$ in deterministic polynomial time in $n$.
For the same $n$, a uniformly random labeled simple cubic graph has diameter $D+1$ with probability tending to one.
At prescribed diameter $D$, the ratio of the constructed order to the random threshold order tends to $2/\lambda$.
Our construction assigns cyclic shifts to the edges of a high-girth Ramanujan graph.
Translation symmetry reduces the number of distances to check.
When two distinct walks require the same shift on an edge, their signed traversal counts either yield a short route or give a linear constraint of low multiplicity.
We bound the probability of failure by counting independent constraints and use conditional expectations to choose the shifts deterministically.
\end{abstract}

\begingroup\small\tableofcontents\endgroup
\clearpage
\section{Introduction}
How many vertices can a cubic graph have if every pair must be joined within $D$ steps?
A breadth-first exploration gives the Moore bound
\[
 1+3\sum_{j=0}^{D-1}2^j=3\cdot2^D-2
\]
on the order of any such graph~\cite{MS}. For a uniformly random cubic graph of order $n$, the classical estimates of Bollob\'as and Fernandez de la Vega~\cite[Theorems 1 and 3]{BF} place the diameter within a bounded additive term of $\log n+\log\log n$ with high probability. Can a deterministic construction save a step at the same order?

Throughout, $\log=\log_2$ and $\ln$ denotes the natural logarithm.
Write $R_n$ for a uniformly chosen simple cubic graph on the labeled vertex set $\{1,\dots,n\}$, for even $n\ge4$. A disconnected graph has infinite diameter. An event holds with high probability if its probability tends to one.

\begin{theorem}\label{main}
Fix a rational $\lambda\in(1,2)$. For every sufficiently large integer $D$, a deterministic algorithm constructs a simple cubic graph $G_D$ in time polynomial in its order $n=n(D)$. As $D\to\infty$,
\[
 n=\left(\frac{3}{\lambda}+o(1)\right)\frac{2^D}{D\ln 2},
 \qquad \diam G_D\le D,\qquad
 \Pr(\diam R_n=D+1)\longrightarrow 1.
\]
\end{theorem}

\paragraph{Order at a prescribed diameter.}
Theorem~\ref{random} below gives a precise benchmark. For even orders $n\sim C2^D/(D\ln 2)$ with fixed $C>0$, the probability that $\diam R_n\le D$ tends to one for $C<3/2$ and to zero for $C>3/2$. Indeed, $3\cdot2^D/(n\ln n)\to 3/C$. Writing $n_{\mathrm{rand}}(D)$ for the threshold order, we obtain from Theorem~\ref{main}
\[
 n_{\mathrm{rand}}(D)=\frac{3}{2}\frac{2^D}{D\ln 2},
 \qquad
 \frac{|V(G_D)|}{n_{\mathrm{rand}}(D)}\longrightarrow\frac{2}{\lambda}.
\]
For example, $\lambda=6/5$ gives a limiting ratio of $5/3$. Choosing $\lambda$ closer to one makes the ratio approach two from below.

To the best of our knowledge, this is the first deterministic polynomial-time construction of cubic graphs whose asymptotic order at a prescribed diameter exceeds the corresponding threshold for uniformly random cubic graphs by a factor arbitrarily close to two.

Letting the fixed parameter $\lambda$ approach one from above gives the following extremal bound.

\begin{corollary}
Let $N_3(D)$ be the largest order of a simple cubic graph of diameter at most $D$. Then
\[
 \liminf_{D\to\infty}\frac{D\ln 2}{2^D}N_3(D)\ge 3.
\]
For every fixed $\eps>0$ and all sufficiently large $D$, a deterministic algorithm constructs such a graph of order at least $(3-\eps)2^D/(D\ln 2)$ in time polynomial in its order.
\end{corollary}

\begin{proof}
Choose a rational $1<\lambda<2$ with $3/\lambda>3-\eps$. The strict margin absorbs the $o(1)$ term in Theorem~\ref{main} for all sufficiently large $D$.
\end{proof}

The polynomial exponent may depend on $\eps$. To express the comparison in terms of $n$, take logarithms in Theorem~\ref{main}. Since $D\sim\log n$, we obtain
\[
 D=\log n+\log\log n+\log(\lambda\ln 2/3)+o(1).
\]
The one-step improvement concerns the bounded term in the diameter. The coefficient of $\log\log n$ remains one.

\subsection{Background and scope}
Capalbo~\cite{Cap03} gave an explicit family of cubic graphs with diameter at most $1.413\log n+O(1)$. He subsequently constructed an explicit infinite family with diameter $(1+o(1))\log n$~\cite{Cap19,Cap21}, attaining the leading term of the Moore lower bound on diameter. Theorem~\ref{main} controls the additive term in the diameter bound. It gives the asymptotic order for each sufficiently large diameter bound $D$ and compares the resulting graph with a uniform cubic graph of exactly that order.

Gross~\cite{Gross} introduced voltage graphs. Brankovi\'c et al.~\cite{Br} related the diameters of lifts to properties of the underlying voltage assignments.
Loz and \v{S}ir\'a\v{n}~\cite{LS} used randomized searches for assignments to obtain finite degree--diameter records.
Agarwal et al.~\cite{AC} studied expansion in random group lifts, including cyclic lifts of Ramanujan graphs. Jeronimo et al.~\cite{Jer} gave explicit abelian lifts with spectral guarantees.
Christofides, Markstr\"om, and Savvidou~\cite{CMS} study diameter thresholds for random Cayley graphs of growing degree, where the generators are chosen at random.

In our construction the degree stays three while both the base graph and the fibers grow. We use the spectrum of the base to count walks between two prescribed vertices. The main difficulty is to show that the shifts accumulated by these walks cover every residue, even though many walks share edges. Our argument controls how often distinct walks impose the same requirement on a single edge shift.

For the configuration model and the classical diameter bounds, see Wormald~\cite[Section~2, especially Section~2.6]{Wor}. Bollob\'as and Fernandez de la Vega~\cite[p.~134]{BF} suggest a sharper localization for sufficiently large degree.
Riordan and Wormald~\cite[Introduction and reference~38]{RW} report that Sanwalani and Wormald proved concentration of the diameter of a random regular graph on a single value for almost all admissible orders. For the remaining orders they determined the probabilities of the two likely values up to $o(1)$. Riordan and Wormald list that work as being in preparation.
We make no priority claim for the random-graph comparison. Section~\ref{comparison} gives a self-contained argument in the configuration model for the two regimes needed here, using the standard estimate for the probability of simplicity. We do not treat the critical case $\lambda=2$.

\subsection{Two probability estimates}
Set $\Lambda=3\cdot 2^D/n$. In a \emph{cyclic $P$-lift} of a graph $H$, the fiber over each vertex is indexed by $\Z/P\Z$. Orient each edge $e$ once and assign it a shift $X_e\in\Z/P\Z$. For $e:u\to v$, join $(u,a)$ to $(v,a+X_e)$ for every $a$. Reverse traversal uses $-X_e$. A random cyclic lift uses independent uniform shifts. The lift of a simple cubic graph is again simple and cubic.

A connected cubic graph is \emph{Ramanujan} if every adjacency eigenvalue other than $\pm3$ has absolute value at most $2\sqrt 2$.

\begin{theorem}[Cyclic lifts]\label{lift}
Fix $0<\beta<1/4$, $0<c<1$ and $\lambda>1+\beta$. Along a sequence with $D\to\infty$, let $H=H_D$ be a connected nonbipartite simple cubic Ramanujan graph of order $m=2^{(\beta+o(1))D}$ and girth $g\ge cD$. Suppose $P$ is odd, $n=mP$ and $\Lambda=(\lambda+o(1))\ln n$. A random cyclic $P$-lift of $H$ has diameter at most $D$ with high probability. For fixed $\beta,c,\lambda$ and sufficiently large $D$, a deterministic algorithm given $H$, $P$ and $D$ finds suitable shifts in time polynomial in $n$.
\end{theorem}

\begin{theorem}[Uniform cubic graphs]\label{random}
Let $n$ tend to infinity through even integers and let $D=D(n)$ be an integer such that $\Lambda=(\lambda+o(1))\ln n$ for a fixed $\lambda\in(0,2)\cup(2,\infty)$. Then
\[
 \Pr(\diam R_n\le D)\longrightarrow
 \begin{cases}0&\lambda<2,\\1&\lambda>2.\end{cases}
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{main} from the two estimates]
Choose a rational $0<\beta<\min(1/4,\lambda-1)$. Proposition~\ref{base} in the appendix supplies a base with $\log m=\beta D+O(1)$ and $g\ge(\log m)/2$. Take $P$ to be the positive odd integer nearest to
\[
 \frac{3\cdot 2^D}{\lambda mD L_D},\qquad L_D=\sum_{i=1}^D\frac{2^{-i}}{i}.
\]
Break ties upward. The rational number $L_D$ tends to $\ln 2$ and can be computed exactly in polynomial time in $D$ using the common denominator $2^D D!$. The quantity being rounded grows exponentially, so rounding has relative cost $o(1)$. Hence $n=mP$ has the stated asymptotics and $\ln n\sim D\ln 2$.

Theorem~\ref{lift} applies with $c=\beta/3$ and gives the deterministic construction. At diameter $D$, the limiting ratio $\Lambda/\ln n$ is $\lambda<2$. At $D+1$ it is $2\lambda>2$. Applying Theorem~\ref{random} at both values shows that $\Pr(D<\diam R_n\le D+1)\to1$.
\end{proof}

\paragraph{Guide to the proof.}
Sections~\ref{s1}--\ref{s2} reduce the diameter problem to a family of walks.
Sections~\ref{s3}--\ref{s4} control coincidences of the shifts they require.
Section~\ref{s5} proves the lift theorem assuming the edge order constructed in Section~\ref{s6}.
The random comparison in Section~\ref{comparison} and the arithmetic construction in Appendix~\ref{s7} can be read independently.

\section{The covering problem}\label{s1}

We begin the proof of Theorem~\ref{lift}. Write $X=(X_e)_{e\in E(H)}$. For a walk $W$ in $H$, let $c_W(e)$ be the number of traversals of $e$ in its chosen orientation minus the number in reverse. Call $c_W\in\Z^{E(H)}$ the \emph{signed traversal vector} of $W$. A \emph{request} is a triple
\[
 q=(x,y,r)\in V(H)^2\times\Z/P\Z.
\]
A walk \emph{serves} $q$ if it goes from $x$ to $y$ in at most $D$ steps and $c_W\cdot X\equiv r\pmod P$. The empty walk serves $(x,x,0)$, so we omit these requests.

A walk serving $q$ lifts from $(x,a)$ to $(y,a+r)$ for every $a$, because simultaneous translation in all fibers is an automorphism. Conversely, any path from $(x,0)$ to $(y,r)$ projects to a walk of displacement $r$. Thus the lift has diameter at most $D$ exactly when every request is served. This includes requests with $x=y$ and $r\ne0$.

Since $2^D=\Theta(n\ln n)$, we have $\log n=D+O(\log D)$, $m=n^{\beta+o(1)}$ and $P=n^{1-\beta+o(1)}$. The number of requests is at most $m^2P=n^{1+\beta+o(1)}$. It will suffice to show, uniformly for every request $q$ and every fixed $\zeta>0$, that
\[
 \Pr(q\text{ fails})=O(n^{-\lambda+\zeta}).
\]
Indeed we can take $\zeta<\lambda-1-\beta$.

The exponent $\lambda$ has a simple heuristic explanation. Each ordered pair of base vertices admits about $\lambda P\ln n$ candidate walks, as shown in \eqref{e2}. If their displacements were independent and uniform, a prescribed residue would be missed with probability
\[
 (1-1/P)^{(\lambda+o(1))P\ln n}=n^{-\lambda+o(1)}.
\]
The actual displacements are linear forms in the same shifts. To recover this exponent, we reveal the shifts in a carefully chosen order. Each walk specifies a value for its last unknown shift. We show that if many of these values coincide and the request still fails, many linearly independent equations must hold simultaneously.

Fix a rational $0<\eta<1/8$ so small that $(1-4\eta)\lambda>1+\beta$. We may shrink it further for a given $\zeta$. Constants in the lift argument are independent of $D$ and all estimates are uniform in the endpoints. Integer vectors will always be compared over $\Z$ unless a modulus is indicated.

\section{Preparing the walks}\label{s2}

\subsection{Mixing and conditioning}
We use the polynomial method for non-backtracking walks~\cite{ABLS}. Such a walk takes a uniform first step and then chooses uniformly between the two edges that do not immediately reverse the previous step. Let $P_t(u,v)$ be the probability of being at $v$ after $t$ steps starting at $u$. The estimate we need is
\begin{equation}\label{e1}
\|P_t-J\|_{\mathrm{op}}\le C(t+1)2^{-t/2},\qquad J_{uv}=1/m.
\end{equation}
To verify this estimate, let $A$ denote the adjacency matrix and let $B_t(u,v)$ count non-backtracking walks of length $t$ from $u$ to $v$. Removing immediate reversals gives
\[
 B_0=I,\quad B_1=A,\quad B_2=A^2-3I,\quad
 B_t=AB_{t-1}-2B_{t-2}\quad(t\ge3).
\]
Consequently $\sum_{t\ge0}B_t z^t=(1-z^2)(I-zA+2z^2I)^{-1}$.
At an eigenvalue $2\sqrt2\cos\theta$ of $A$, the eigenvalue of $B_t$ for $t\ge1$ is
\[
 2^{t/2}\bigl(U_t(\cos\theta)-\tfrac12U_{t-2}(\cos\theta)\bigr),
\]
where $U_j$ is the Chebyshev polynomial of the second kind and $U_{-1}=0$.
The bound $|U_j(\cos\theta)|\le j+1$ follows from the sine formula and continuity.
Every eigenvalue except the simple eigenvalue $3$ admits this parametrization by the Ramanujan and nonbipartiteness assumptions.
Dividing by $3\cdot2^{t-1}$ gives \eqref{e1}, since the constant eigenspace contributes $J$. Take $P_0=I$.

Put $I_D=\{D-\lceil\log D\rceil,\dots,D\}$. Throughout this window, $mD2^{-d/2}=o(1)$.
Thus $P_d(x,y)=(1+o(1))/m$ and the number of non-backtracking walks from $x$ to $y$ in this window is
\begin{equation}\label{e2}
\sum_{d\in I_D}B_d(x,y)=(1+o(1))\sum_{d\in I_D}3\cdot2^{d-1}/m
  =(\lambda+o(1))P\ln n.
\end{equation}
The last equality uses $\sum_{d\in I_D}3\cdot2^{d-1}=3\cdot2^D(1-O(D^{-1}))$ and the hypothesis on $\Lambda$. A \emph{bridge} is a walk sampled uniformly from these walks for fixed $x,y$ and fixed $d\in I_D$. A stationary walk starts at a uniform vertex and takes a uniform first step. At each step the directed edge is uniform over all directed edges because the transition matrix on directed edges is doubly stochastic.

\begin{lemma}[Bridge comparison]\label{bridge}
For sufficiently large $D$, let $d\in I_D$ and consider a $d$-step walk from $x$. Conditioning on its endpoint being $y$ increases the probability of any event on the first $\lceil d/2\rceil$ steps by at most a factor of two. The same holds starting from $y$ in reverse.
For any fixed $\xi>0$, the law of a segment with at least $(2\beta+\xi)D$ steps on each side is bounded by four times its stationary law.
\end{lemma}
\begin{proof}
After a prescribed incoming edge, a continuation has density at most $3/2$ relative to a fresh walk from the current vertex, since the first choice is restricted to two of three edges. For $t\ge(2\beta+\xi)D$ and $t\le D$, \eqref{e1} gives $P_t(u,v)=(1+o(1))/m$. After the first half such a margin exists because $\beta<1/4$. Divide the completion bound $(3/2+o(1))/m$ by $P_d(x,y)$ and use reversal for the other half.

At the start of an interior segment, the unconditioned distribution has density $1+o(1)$ relative to the uniform distribution. The first step of the segment contributes a factor of at most $3/2$, and the conditional probability of completion is at most $(3/2+o(1))/m$. Dividing by $P_d(x,y)$ gives a density bound of $9/4+o(1)<4$.
\end{proof}

\subsection{Assigning walks to edges}

\begin{lemma}[Edge order]\label{order}
There is a total order on $E(H)$, common to all requests, and a constant $\tau>0$ with the following property. For every ordered pair $(x,y)$ there is an exceptional set $E_{xy}\subseteq E(H)$ of at most two edges, independent of $d$ and $r$. For each $d\in I_D$, with bridge probability at least $1-\eta$, the walk uses an edge outside $E_{xy}$ and every traversal of the greatest such edge occurs outside the first and last $\lfloor\tau D\rfloor$ steps. The order and exceptional sets can be constructed in polynomial time.
\end{lemma}

We prove Lemma~\ref{order} in Section~\ref{s6}.

Shrink $\tau$ so that $\tau<\min(c/10,\beta/10)$ and set $s=\lfloor\tau D/10\rfloor$.
For each pair, discard the walks that fail the condition in Lemma~\ref{order}. Index the vertices of a walk from $0$ to $d$, and discard the walk also in either of the following cases.

\begin{itemize}
\item A repeated vertex has an occurrence between indices $s$ and $d-s$ inclusive.
\item A vertex between indices $4s$ and $d-4s$ is at graph distance at most $s$ from $x$ or $y$.
\end{itemize}

\begin{lemma}[Retained walks]\label{retained}
For each $x,y$ the retained walks have pairwise distinct signed vectors, with coordinates of absolute value at most two. Each traverses its greatest nonexceptional edge exactly once. Write $N_i$ for the number assigned to edge $i$ in this way. Then $N=\sum_i N_i\ge(1-2\eta)\lambda P\ln n$ and, for some constant $\delta>0$, $\max_i N_i\le Pn^{-\delta}$.
\end{lemma}
\begin{proof}
\emph{Losses.} A repeat at indices $i,i+t$ in the first exclusion requires $t\ge g$, since the closed subwalk contains a cycle, and $d-t\ge s$, since at least one occurrence lies in the indicated interval.
Split the unconditioned walk at those indices. Removing restrictions on incoming edges at the two joins bounds the probability of a repeat and completion at $y$ by
\[
(3/2)^2\max_z P_t(z,z)\,(P_iP_{d-i-t})(x,y).
\]
Here $P_0=I$. Since $P_iP_j-J=(P_i-J)(P_j-J)$, we can apply the operator estimate to both pieces. By \eqref{e1}, the factors apart from the constant are at most $m^{-1}+O(D2^{-t/2})$ and $m^{-1}+O(D^2 2^{-(d-t)/2})$ respectively. After conditioning, this gives at most
\[
O(m^{-1}+D2^{-g/2}+D^2 2^{-s/2}+mD^3 2^{-d/2})
\]
per pair of positions. This is exponentially small, so summing over $O(D^2)$ pairs costs $o(1)$. For the second exclusion, view the walk from the nearer end in time. The index is at least $4s$ steps from that end. Lemma~\ref{bridge}, the ball size bound $3\cdot2^s-2$ and \eqref{e1} give probability $O(2^s(m^{-1}+D2^{-2s}))$ at that index. Summing over the indices costs $o(1)$ since $s=\lfloor\tau D/10\rfloor$ and $\tau<\beta/10$.

\emph{Recovering the walk.} Any repeated vertex occurs only in the two end pieces of length $s$. Each such piece is simple by girth, so every edge occurs at most twice. Every edge on the arc from index $4s$ to $d-4s$ occurs exactly once. By Lemma~\ref{order}, every traversal of the greatest nonexceptional edge lies outside both end windows of length $\lfloor\tau D\rfloor$. Its endpoints therefore lie in the interval of indices $[s,d-s]$, so this edge also occurs exactly once.

Suppose a second retained walk has the same vector. Each edge of the middle arc must occur in the indicated direction on the second walk. Every vertex of the arc is farther than $s$ from both $x$ and $y$ in $H$, so its occurrences on the second walk must lie outside the two end pieces. The first exclusion then forces each such vertex to occur exactly once. At every internal vertex of the arc, the incoming and outgoing arc edges must therefore be consecutive.
The two remaining portions of the second walk have combined length at most $8s+\lceil\log D\rceil<g/2$. Each is simple, and two distinct simple paths of length less than $g/2$ between the same vertices would contain a cycle shorter than $g$. Both attachments therefore coincide with the original ones. This argument also covers $x=y$ and different candidate lengths.

\emph{Sizes.} The loss is at most $\eta+o(1)$ in each length, yielding the stated lower bound by \eqref{e2}. Call the walks assigned to an edge its \emph{bucket}. For some fixed $\delta>0$ we have
\begin{equation}\label{e3}
\max_i N_i \le P n^{-\delta}.
\end{equation}
Indeed, a traversal of the bucket edge is at least $\lfloor\tau D\rfloor-O(1)$ steps from each end. For a fixed position, view the walk from the nearer end. By Lemma~\ref{bridge} and \eqref{e1}, the probability of traversing a specified edge there is $O(m^{-1}+D2^{-\tau D/2})$. Sum over positions and use \eqref{e2}. The exponential decay absorbs all polynomial factors in $D$.
\end{proof}

\section{What a collision means}\label{s3}

Fix a nontrivial request $q=(x,y,r)$. Temporarily reveal its exceptional shifts first, then reveal all other shifts in the common order. Before revealing $X_i$, all other variables of every walk in bucket $i$ are known. Since $c_W(i)=\pm1$, exactly one choice of $X_i$ makes that walk serve $q$. We call this value its \emph{offer}. The required equality in $\Z/P\Z$ is
\[
X_i=\alpha_W\left(r-\sum_{e\ne i}c_W(e)X_e\right),
 \qquad \alpha_W=c_W(i)\in\{1,-1\}.
\]
A \emph{collision} occurs when two distinct walks $W,W'$ in the same bucket make the same offer. Equivalently,
\begin{equation}\label{e4}
v\cdot X=(\alpha_W-\alpha_{W'})r,\qquad
 v=\alpha_W c_W-\alpha_{W'}c_{W'}.
\end{equation}
The equality in \eqref{e4} is modulo $P$, but we define $v$ over $\Z$ and take $\supp v=\{e:v(e)\ne0\}$ before reducing modulo $P$. The coefficient $v(i)=\alpha_W^2-\alpha_{W'}^2$ vanishes. We retain the coordinates of the exceptional edges in $v$, including when their shifts have been revealed. With the boundary of an oriented edge defined as head minus tail, telescoping gives
\[
 \partial v=(\alpha_W-\alpha_{W'})(\mathbf{1}_y-\mathbf{1}_x).
\]

\begin{lemma}[Small support]\label{short}
If two distinct walks in one bucket collide and $|\supp v|<cD$ in \eqref{e4}, a path of length less than $D$ serves the request.
\end{lemma}
\begin{proof}
The support is a forest by girth. An integer flow on a forest is uniquely determined by its boundary, as one sees by successively deleting leaves.
Equal signs would give $v=0$, contradicting Lemma~\ref{retained}.
For opposite signs and $x=y$ the boundary again vanishes, and \eqref{e4} forces $2r=0$. This contradicts $r\ne0$ because $P$ is odd.

It remains that $x\ne y$ and $\alpha_W-\alpha_{W'}=\pm2$.
The two vertices belong to the same component, since the boundary sums to zero on each component. Let $L$ be the unique $x$--$y$ path in that component. The flow with the prescribed boundary must be
$v=(\alpha_W-\alpha_{W'})c_L$. Cancel the factor $\pm2$ in \eqref{e4} modulo $P$. Then $c_L\cdot X=r$ and $|L|<cD<D$.
\end{proof}

In particular a failed request has no collision of small support. The next bound is deterministic and counts candidate pairs before any shifts are drawn.

\begin{lemma}[Multiplicity]\label{mult}
Fix a request. In each bucket choose one ordering of every unordered pair of distinct walks. After decreasing $\delta$ in \eqref{e3} if necessary, each integer vector $v$ with $|\supp v|\ge cD$ arises from at most $Pn^{-\delta}$ such pairs across all buckets.
\end{lemma}
\begin{proof}
Fix an attainable $v$. The set $U$ of endpoints of its support has size at most $4D$. One of the two walks uses at least $cD/2$ distinct support edges. In its first half or its reversed last half it therefore visits $U$ at least $cD/4-O(1)$ times. The first and last of these visits are at least $cD/5$ steps apart for large $D$. Fix two times at least this far apart. To bound the probability of visits at both times, first work under the unconditioned law and reveal the history through the earlier time. By \eqref{e1} and Lemma~\ref{bridge}, the bridge probability of the two visits is at most
\[
O\big(D(m^{-1}+D2^{-cD/10})\big),
\]
where the factor $O(D)$ accounts for the choices of the second vertex in $U$. Summing over pairs of times and using \eqref{e2} bounds the number of possible walks in this role by
\[
 O\bigl(P\ln n\,D^3(m^{-1}+D2^{-cD/10})\bigr).
\]
For fixed $v$, specifying one walk, its position in the ordered pair and both signs determines the other signed vector over $\Z$ by the definition of $v$ in \eqref{e4}. Lemma~\ref{retained} then determines the other walk. The number of choices for the position and signs is bounded by an absolute constant. Thus the maximum multiplicity $\Delta$ satisfies
\begin{equation}\label{e5}
\Delta\le P n^{-\delta}.
\end{equation}
For instance $\delta=\min(\beta,c,\tau)/100$ works in both \eqref{e3} and \eqref{e5} for large $D$.
\end{proof}

\section{Counting only independent collisions}\label{s4}

For a fixed request, list one equation \eqref{e4} for each pair in Lemma~\ref{mult} with $|\supp v|\ge cD$. By \eqref{e2} and \eqref{e3}, the length $M$ of the list satisfies, for large $D$,
\[
M\le \sum_i N_i^2\le N\max_i N_i\le P^2 n^{-\delta/2}.
\]
Count repeated equations with their multiplicities. Give every edge an independent uniform shift, including the exceptional edges. Let $Z$ be the number of list entries satisfied by the resulting assignment.

For a fixed integer $k\ge1$ let $T$ count ordered $k$-tuples of true list entries whose coefficient vectors are linearly independent over $\Q$. This rank is measured on the full edge set. We first show why it is useful even when $\Z/P\Z$ is not a field.

\begin{lemma}[Independent equations]\label{rank}
For all sufficiently large $D$, $Z\ge P$ implies $T\ge(P/2)^k$. Under independent uniform shifts we have $\E T\le C_k M^k/P^k$, where $C_k$ depends only on $k$.
\end{lemma}
\begin{proof}

\begin{enumerate}
\item \textbf{If $Z\ge P$, then $T\ge(P/2)^k$.} Each coordinate of a coefficient vector lies in $\{-4,\ldots,4\}$. A subspace of $\Q^{E(H)}$ of dimension $j$ contains at most $9^j$ such vectors because projection onto some $j$ coordinates is injective there. By \eqref{e5}, after choosing $j<k$ independent true equations, at most $9^j\Delta<P/2$ entries of the list lie in their span. Thus at least $P/2$ choices extend each partial tuple. Multiplying these bounds over $j=0,\ldots,k-1$ proves the assertion.
\item \textbf{Expectation.} For a fixed independent tuple, take a $k\times k$ submatrix of the coefficient matrix that is nonsingular over $\Q$, and write $a$ for its integer determinant. By the determinant expansion, $1\le |a|\le k!4^k$. Condition on every variable outside those columns. The adjugate identity implies that each remaining coordinate must solve a congruence $aX_j\equiv b_j\pmod P$. Each congruence has at most $\gcd(|a|,P)\le |a|$ solutions. Hence the conditional probability is at most $(k!4^k)^k/P^k$. Sum over at most $M^k$ tuples.
\end{enumerate}
\end{proof}
Combining Lemma~\ref{rank} with the bound on $M$ yields
\begin{equation}\label{e6}
\mathbb{E}\left[\frac{T}{(P/2)^k}\right]
 \le C'_k n^{-k\delta/2}.
\end{equation}
Fix an integer $k$ with $k\delta/2>\max(3,\lambda)$. Summing \eqref{e6} over at most $n^2$ requests gives $o(1)$. There is no need to take a union bound over assignments to the exceptional edges.

\section{Covering all requests}\label{s5}

\subsection{A bound for one request}
For this calculation only, condition on the exceptional shifts for $q$. Write $\mathcal F_i$ for the information after revealing the first $i$ nonexceptional shifts in order, relabeling these edges locally. Let $A_i$ be the set of distinct offers in bucket $i$ and put $h_i=|A_i|$. Both are $\mathcal F_{i-1}$-measurable. Empty buckets have $h_i=0$. Define $F_0=1$ and
\[
 F_i=F_{i-1}\frac{\mathbf{1}_{\{X_i\notin A_i\}}}{1-h_i/P}.
\]
The denominator is positive since $h_i\le N_i<P$ by \eqref{e3}. Conditional uniformity gives $\E[F_i\mid\mathcal F_{i-1}]=F_{i-1}$. Write $F$ for the terminal value. In particular $\E F=1$ after averaging over the exceptional shifts. This conditioning is local to the score calculation. Conditioning on those shifts in Lemma~\ref{rank} could destroy the rank bound.

If $q$ fails, all offers are rejected and Lemma~\ref{short} ensures that every collision is counted by $Z$. In one bucket, a class of $b$ equal offers contributes $b-1$ to $N_i-h_i$ and $\binom b2\ge b-1$ to $Z$. If also $Z<P$, summing over classes and applying $-\ln(1-t)\ge t$ gives
\[
\sum_i h_i\ge N-Z,\qquad
 F\ge\exp((N-Z)/P)\ge e^{-1}n^{(1-2\eta)\lambda}.
\]
Choose a rational $a$ with $1+\beta<a<(1-2\eta)\lambda$ and put $B=\lfloor n^a\rfloor$. For all sufficiently large $D$ the indicator of failure is bounded pointwise by
\begin{equation}\label{e7}
\Psi_q=\frac{T_q}{(P/2)^k}+\frac{F_q}{B}.
\end{equation}
For $Z\ge P$ the first term in \eqref{e7} is at least one by Lemma~\ref{rank}. For a failure with $Z<P$, we have $F_q\ge e^{-1}n^{(1-2\eta)\lambda}>B$ for sufficiently large $D$. By \eqref{e6},
\[
 \Pr(q\text{ fails})\le \E\Psi_q\le C'_k n^{-k\delta/2}+B^{-1}.
\]
Taking $\eta$ sufficiently small permits $a>\lambda-\zeta$, as promised in Section~\ref{s1}. For the simultaneous conclusion it suffices that $a>1+\beta$, since
\[
 \E\sum_q\Psi_q\le o(1)+m^2P/B=o(1).
\]
Any failed request makes the sum at least one. This proves the probabilistic assertion subject to Lemma~\ref{order}.

\subsection{Choosing the shifts deterministically}
We use the method of conditional expectations~\cite{Rag}. Return to the global order. For a prefix assignment $\mathcal A$ define $\Phi(\mathcal A)=\E[\sum_q\Psi_q\mid\mathcal A]$. To evaluate it, write $E_q=E_{xy}$ for request $q=(x,y,r)$ and $U_q=E_q\setminus\operatorname{dom}(\mathcal A)$. Then
\[
 \Phi(\mathcal A)=\sum_q\left(
 \frac{\E[T_q\mid\mathcal A]}{(P/2)^k}
 +\frac{\sum_{\xi} F_q(\mathcal A,\xi)}
 {B P^{|U_q|}}
 \right).
\]
Here $\xi$ ranges over the $P^{|U_q|}$ assignments to $U_q$. For fixed $\xi$, the shifts in $\mathcal A$ together with $\xi$ specify all the exceptional shifts and an initial segment of the nonexceptional shifts in the order for $q$. Write $F_q(\mathcal A,\xi)$ for the score at that point. The martingale identity identifies it with the conditional mean of the terminal score. Averaging over $\xi$ gives the displayed formula, even for exceptional edges that occur late in the global order.

\paragraph{Algorithm.}
Construct the order and the retained buckets, and initialize $\mathcal A$ to the empty assignment. At the next edge $e$, choose the smallest representative $t\in\{0,\ldots,P-1\}$ minimizing $\Phi(\mathcal A\cup\{X_e=t\})$ and extend $\mathcal A$ accordingly. The average of the $P$ candidate values equals $\Phi(\mathcal A)$ by conditional expectation. The potential starts below one and never increases. At termination it equals $\sum_q\Psi_q$, so no request fails.

\paragraph{Bit complexity.}
There are $O(m2^D)$ candidate walks, $m^2P$ requests before exclusions and at most $P^2$ choices of $\xi$ per request. A list of length $M$ has at most $M^k$ ordered tuples of size $k$. Independence can be checked by rational elimination. For an independent tuple, write $b$ for its right side and $b_0$ for the contribution from assigned edges. Initialize a table on $(\Z/P\Z)^k$ by $f_0(z)=\mathbf{1}_{\{z=b_0\}}$. For each remaining coefficient column $u_j$, update
\[
 f_j(z)=\frac1P\sum_{t=0}^{P-1} f_{j-1}(z-tu_j).
\]
The final entry at $b$ is the conditional probability of this tuple. This computation remains valid after the remaining columns lose rank.

The table has $P^k$ entries with common denominator dividing $P^{|E(H)|}$. Every nonzero stopped score is a product of at most $|E(H)|$ fractions $P/(P-h_i)$. Thus each summand has polynomial bit length, and a product of the denominators of polynomially many summands still has polynomial bit length. Rational $a$ allows $B$ to be found by integer root extraction. We may take rational lower bounds for $c,\tau,\delta$ in all tests. Since $2^D=O(n\ln n)$ and $k$ is fixed, this proves polynomial bit complexity. The degree of the polynomial can be large and need not be uniform as $\lambda$ decreases to one.

\paragraph{Size of the tuple parameter.}
For $\lambda=6/5$, the condition $(1-4\eta)\lambda>1+\beta$ in Section~\ref{s1} implies $\eta<1/24$. Section~\ref{s6} requires $b<1$, $e^{-bC_0}<\eta/100$ and $\tau<\eta/(40C_0)$. Thus $C_0>\ln(2400)$, so the integer $C_0$ is at least eight. With the explicit choice of $\delta$ in the proof of Lemma~\ref{mult}, we obtain
\[
 \delta=\frac{\min(\beta,c,\tau)}{100}
 <\frac{1}{24\cdot40\cdot8\cdot100}=\frac{1}{768\,000},
 \qquad k>\frac{6}{\delta}>4\,608\,000.
\]
For example, take $\beta=1/10$, $c=1/30$, $\eta=1/50$, $b=59/100$, $C_0=15$ and $\tau=1/(32\,000)$. These choices give $\delta=1/(3\,200\,000)$ and require $k>19\,200\,000$. This illustrates the cost of the particular sufficient conditions used in the proof. It gives no lower bound on the complexity of other algorithms.

\section{Proof of the ordering lemma}\label{s6}

We place a sparse set $R$ of edges last in the order. A typical bridge should meet $R$ in its middle. Near an endpoint, however, a single edge can occur in many bridges. We separate the edges of $R$ so that at most one edge per endpoint needs to be set aside.

Choose a rational $b$ with $0<b<1-4\beta$ and an integer $C_0$ large enough that $e^{-b C_0}<\eta/100$. Put $\ell=\lfloor bD\rfloor$, $\rho=C_0/D$, $a=\lfloor(\log D)/5\rfloor$, and $t_0=\lceil20\log D\rceil$. We seek a set $R$ with the following properties.

\begin{itemize}
\item Distinct edges in $R$ have distance greater than $a$, measured between their closest endpoints.
\item A stationary non-backtracking walk of length $\ell$ avoids $R$ with probability less than $\eta/20$.
\item From every starting vertex the probability of traversing an edge in $R$ at step $t_0$ is at most $2\rho$.
\end{itemize}

For any step $t>t_0$, condition on the walk up to time $t-t_0$. The last condition bounds the probability of using $R$ at step $t$ by $3\rho$. Starting with a prescribed incoming edge costs at most the factor $3/2$.

\paragraph{Selecting the edges.} Mark edges independently with probability $\rho$, then delete all marks within distance $a$ of another mark. The probability of missing the surviving set is at most the probability of missing the initial marks plus $\ell/|E(H)|$ times the number of ordered pairs of distinct marks at distance at most $a$. Indeed, each deleted mark belongs to such a pair, and each stationary step traverses a uniform edge. Each edge has $O(2^a)$ possible partners. The expected upper bound is therefore at most
\[
(1-\rho)^\ell+o(1)+O(\ell\,2^a\rho^2)<\eta/50
\]
for large $D$. For the first term, a stationary walk is simple with probability $1-o(1)$ by summing \eqref{e1} over pairs of positions at gaps at least $g$.

For each vertex $x$, let $w_e$ denote the probability that the walk from $x$ uses edge $e$ on step $t_0$. Applying \eqref{e1} at time $t_0-1$ to the two endpoints gives $\max_e w_e\le D^{-7}$ for large $D$, and $\sum_e w_e=1$. Let $I_e$ be the indicator that $e$ was initially marked. For each $x$, add to the preceding upper bound the quantity
\[
\frac{\prod_e(1+D^4 w_e I_e)}
 {(1+1/D)^{\lfloor(3/2)D^5\rho\rfloor}} .
\]
If $\sum w_e I_e>2\rho$, the numerator has natural logarithm at least $(1-D^{-3})2D^4\rho$ by $\ln(1+u)\ge u-u^2/2$ for $u\ge0$. The denominator has natural logarithm $(3/2+o(1))D^4\rho$, so the product ratio exceeds one. By independence the expected numerator is $\prod_e(1+D^4\rho w_e)\le\exp(D^4\rho)$. Thus the expected ratio is at most $\exp(-(1/2-o(1))D^4\rho)$. Even summed over all starts this is $o(1)$. The combined bound has expectation below $\eta/20$. Each conditional expectation is computable in polynomial time. The initial miss term is an average over $\ell$-step walks with one factor per distinct edge, and the other terms are pair counts and products of independent factors. Fix each mark to avoid increasing the conditional expectation. Deleting close marks then gives all three properties.

More explicitly, an unevaluated mark contributes a factor $1-\rho$ to a given walk's miss probability, once per distinct edge. An edge fixed as marked makes that probability zero and a fixed unmarked edge contributes one. The product for each start is evaluated by replacing unknown indicators with $\rho$. All computations are rational. The walk counts are $O(m2^\ell+m2^{t_0})$, and the integer exponents in the product bound are polynomial in $D$. Thus the choice of marks also has polynomial bit complexity.

\paragraph{Using the separated edges.} Place all edges of $R$ after the other edges, breaking ties arbitrarily. Set $r_0=\lfloor a/3\rfloor$. For the pair $(x,y)$ set aside every edge of $R$ with an endpoint within distance $r_0$ of $x$ or $y$. Since $2r_0\le a$, there is at most one such edge per endpoint. As $(1-b)/2>2\beta$, Lemma~\ref{bridge} applies to a centered segment of length $\ell$. The probability that this segment misses $R$ is at most $4\eta/20$. The probability that it visits an exceptional edge is at most $8\ell/|E(H)|=o(1)$ by the same lemma.

The ball of radius $t_0$ around $x$ is a tree for large $D$, since $2t_0+1<g$. The first $r_0$ levels contain no nonexceptional edge of $R$. At depth $t$ with $r_0<t\le t_0$, group paths by their prefix of length $t-r_0$. Among the $2^{r_0}$ continuations of a prefix, at most one ends in an edge of $R$, by separation. The total probability of meeting a nonexceptional edge of $R$ through step $t_0$ is at most $t_0\,2^{-r_0}=o(1)$.

Steps after $t_0$ through $\lfloor\tau D\rfloor$ contribute at most $3\rho\tau D$ before bridge conditioning. Apply Lemma~\ref{bridge} at both ends, reversing the walk at $y$. The probability of a nonexceptional hit in either end window is at most $12C_0\tau+o(1)$. Choose $0<\tau<\min(c/10,\beta/10,\eta/(40C_0),1/10)$. The total excluded fraction is at most $4\eta/20+12C_0\tau+o(1)<\eta$. Every remaining walk meets a nonexceptional edge of $R$ in the middle and none in the end windows. Its greatest nonexceptional edge therefore satisfies Lemma~\ref{order}. This completes the proof of Theorem~\ref{lift}. \hfill$\square$

\section{The diameter of a uniform cubic graph}\label{comparison}
We prove Theorem~\ref{random} in the configuration model~\cite{Bol,BF}. Give each vertex three labeled half-edges, also called stubs, and choose a uniform perfect matching of the $3n$ stubs. Each simple labeled cubic graph has $(3!)^n$ preimages, and the probability of simplicity stays bounded away from zero~\cite{Bol,Jan}. We call two vertices \emph{far} if their distance exceeds $D$, allowing infinite distance.

The goal is to count far pairs. The probability scale for one pair is suggested by the absence of contacts between two growing neighborhoods. For the lower bound on diameter, we must also estimate joint probabilities when neighborhoods of different pairs meet. A few early contacts can change the sizes of later frontiers by a constant fraction. We track this loss explicitly. Symbols in this section are local, except for $n,D,\lambda,\Lambda$ and $R_n$.

\subsection{Exploring one or two pairs}

Let $h=\lfloor D/2\rfloor$, so $2^h=\Theta(\sqrt{n\ln n})$. Consider one pair, two disjoint pairs, or two distinct pairs sharing a root. Assign a color to each distinct root. Colors forming one of the specified pairs are called partners. A shared color has two partners.

Grow disjoint trees simultaneously in rounds $t=0,\ldots,h-1$. Each root starts with three free half-edges at depth zero. Within a round take colors in a fixed order. Expose the mates of all still-free half-edges at depth $t$ of that color, skipping any already consumed. If the mate is at a new vertex, claim that vertex for the color at depth $t+1$ and put its other two half-edges on the new frontier. If the mate is at an already claimed vertex, call the step a collision and consume both half-edges, without adding a vertex. When the mate belongs to a partner color, the step is forbidden. It would exhibit a path of length at most $2t+2\le D$.

For odd $D$ also check for edges between the final depth-$h$ frontiers of partner colors. Expose the still-free half-edges on one side of each pair, choosing the shared root as the side to expose for a two-edge star. There is no need to grow further trees in this check. Pairing to a partner frontier is forbidden. Count a pairing to any already claimed vertex as a collision here as well.

For all specified pairs to be far, the exploration must avoid every forbidden step. For one pair this condition is also sufficient. In the absence of contact the explorations discover the two full radius-$h$ balls by breadth-first search. A path of length at most $2h$ would force these balls to intersect. A shortest path of length $2h+1$ would have a middle edge between their boundary layers, which the final check detects when $D$ is odd.

\begin{lemma}[Likelihood of avoidance]\label{like}
At each exposure let $N$ be the number of available mates and $f$ the number forbidden by the current rule. Let $Q$ choose uniformly among the allowed mates at every step, and let $S=\sum f$ along the history. For any event $A$ determined by the exposed history,
\[
 \Pr(A\text{ and avoidance})
 =\E_Q\!\left[\mathbf{1}_A\prod_{\text{steps}}(1-f/N)\right],
 \qquad
 \prod_{\text{steps}}(1-f/N)=\exp(-S/(3n)+o(1)).
\]
The error is uniform over histories. The same conclusions hold when the additional forbidden sets in Section~\ref{lower} are chosen from the exposed history.
\end{lemma}
\begin{proof}
On each allowed history the successive probability ratios are $(N-f)/N$. Multiply them and sum over terminated histories. There are $O(2^h)$ steps, $N=3n-O(2^h)$ and $f=O(2^h)$, so an allowed choice always exists for large $n$. Expanding the logarithm gives
\[
 \sum\ln(1-f/N)=-\sum f/(3n)+O(2^{3h}/n^2).
\]
The error tends to zero because $2^h=O(\sqrt{n\ln n})$.
\end{proof}

If the desired event also depends on unexposed edges, we use necessary conditions on the history for an upper bound and sufficient conditions for a lower bound. In particular, $Q$ is a sequential sampling law. It need not be the original law conditioned on avoidance.

\subsection{Counting forbidden mates}

Without collisions, each color starts round $t$ with $s_t=3\cdot2^t$ free stubs. Each partner pair contributes $s_t^2$ to $S$ while the earlier color is expanded, and $2s_t^2$ while the later one is expanded, since the earlier frontier has been replaced by its children. The final check for odd $D$ adds $s_h^2$ per pair. Collisions can only decrease these contributions. Thus the collision-free upper bound per pair, divided by $3n$, is
\[
\frac{\sum_{t=0}^{h-1}3s_t^2+\mathbf1_{\{D\ {\rm odd}\}}s_h^2}{3n}
 =\frac{3(2^D-1)}{n}=\Lambda-o(1).
\]
For a single pair, Lemma~\ref{like} therefore gives a lower bound of $(1-o(1))e^{-\Lambda}$ on the probability that the pair is far.

For an upper bound on joint probabilities we must allow for histories with smaller frontiers. Fix a small constant $\eta>0$ and let $r=\lfloor\eta\log n\rfloor$, with $\eta<1/4$. Call collisions in rounds $0$ through $r-1$ early. Under $Q$ the chance of at least $k$ early collisions is at most
\[
(C4^r/n)^k
\]
for $k=1,2,3$. Indeed there are $O(2^r)$ exposures and at each one the conditional collision probability is $O(2^r/n)$. Multiply these bounds for any specified $k$ indices, padding shorter histories by null steps, and sum over the indices. Excluding even $O(2^h)$ additional mates leaves a denominator of order $n$, so the bounds persist under the extra rule used below. For the whole exploration take $M=\lceil(\ln n)^2\rceil$. The same counting gives
\[
 Q(\text{more than }M\text{ collisions})
 \le \binom{\lceil C2^h\rceil}{M}(C2^h/n)^M
 \le \left(\frac{C'4^h}{Mn}\right)^M
 =n^{-\omega(1)}.
\]
This remains negligible after division by $e^{-2\Lambda}$, since $\Lambda=O(\ln n)$.

\begin{lemma}[Frontier losses]\label{front}
Suppose there are $k$ early collisions and at most $M$ in total. Let $A_i(t)$ be the number of free stubs of color $i$ at the start of round $t$, using $t=h$ for the final frontier. Put $s_t=3\cdot2^t$ and $u_i=A_i(r)/s_r$. Let $S_0$ count the contributions to $S$ from the original partner constraints. Then
\[
0\le u_i\le1,\qquad \sum_i(1-u_i)\le 2k/3,
\]
and uniformly on these histories
\[
 S_0/(3n)\ge\Lambda\sum_{\{i,j\}\text{ partners}}u_i u_j-o(1).
\]
\end{lemma}
\begin{proof}
Give each free stub of depth $j$ weight $1/(3\cdot2^j)$. Each color starts with weight one. Discovering a new vertex replaces one stub by two stubs of half its weight. Each early collision removes two stubs of weight at most $1/3$ each. At the start of round $r$, the remaining weight of color $i$ is $u_i$, proving the first two bounds. Later collisions remove at most $2/(3\cdot2^r)$ each, so for $r\le t\le h$ we have
\[
A_i(t)/s_t\ge u_i-2M/(3\cdot2^r).
\]
For a partner pair $i,j$ with $i$ preceding $j$ in round $t$, write $a=A_i(t)$ and $b=A_j(t)$.
At least $(a-2M)_+$ stubs of $i$ are exposed, each seeing at least $(b-2M)_+$ free stubs of $j$, where $z_+=\max(z,0)$.
At least $a-2M$ initial stubs of $i$ produce children, and at most $2M$ child stubs disappear in collisions. Thus each of at least $(b-2M)_+$ exposures of $j$ sees at least $(2a-6M)_+$ stubs of $i$. The sum is at least
\[
 (a-2M)_+(b-2M)_++(b-2M)_+(2a-6M)_+
 \ge 3ab-O(Ms_t).
\]
Only the first product is needed for an odd final check, with the exposed color first. A shared root exposes its frontier once, counting the disjoint forbidden sets for its two partners separately.

Discard the rounds before $r$ and substitute the frontier bounds into the geometric sum. The discarded rounds cost $O(4^r/n)$, within-round losses cost $O(M2^h/n)$ and the fractional losses cost $O(\Lambda M/2^r)$. All three terms tend to zero.
\end{proof}

\subsection{Upper bound on the diameter}\label{upper}
Assume $\lambda>2$.
For a fixed pair we bound the probability that it is far \emph{and} the configuration is simple. In round zero, an allowed collision would create a loop or a parallel edge at one root. Thus in any history consistent with simplicity, every early collision consumes two stubs at depths at least one. Their combined weight is at most $1/3$. With $k$ early collisions we obtain $u_1u_2\ge 1-(1-u_1)-(1-u_2)\ge1-k/3$.

Choose $\eta<1/20$. Apply Lemmas~\ref{like} and~\ref{front} separately for $k=0,1,2$ and bound the contribution of three or more early collisions by their probability under $Q$. Apart from the negligible total-collision tail, the result is at most
\[
 \sum_{k=0}^2 O\left(n^{-k(1-2\eta)}
   \exp\bigl(-(1-k/3)\Lambda+o(1)\bigr)\right)
   +O\left(n^{-3(1-2\eta)}\right).
\]
For $0\le k\le 2$, $k(1-2\eta)+(1-k/3)\lambda>2$, and $3(1-2\eta)>2$. Thus the bound is $o(n^{-2})$. Summing over all pairs and conditioning on simplicity proves the upper bound.

\subsection{Lower bound on the diameter}\label{lower}
Assume $0<\lambda<2$. Choose $0<\eta<1/20$ small enough that $1-2\eta>\lambda/2$.
A second moment estimate must account for roots of different pairs that happen to be close. We first restrict the count to pairs whose neighborhoods are trees. This rules out repeated early contacts between two colors. When two roots are adjacent, we obtain a further constraint from the triangle inequality.

Call a pair \emph{good} if it is far and the induced ball of radius $5r$ about each root is a tree. For a specified pair write $p_{\rm tr}$ for this probability. Under the one-pair law $Q$ the probability of a collision through expansion of depth $5r$ is $O(4^{5r+1}/n)=o(1)$ by the same exposure bound as above. The expansion includes edges inside the outer layer. Thus collision-free growth through that round, followed by avoidance for the rest of the exploration, suffices for goodness. The collision-free upper bound on $S$ and Lemma~\ref{like} imply
\[
 p_{\rm tr}\ge (1-o(1))e^{-\Lambda}.
\]

For joint upper bounds, run the disjoint tree exploration on the distinct roots. Record each early collision as a \emph{link} between the two colors involved. A link is \emph{direct} if the colliding edge joins the two roots, and \emph{indirect} otherwise. If both specified pairs are good, the following restrictions hold.

\begin{itemize}
\item A link puts its two roots at distance at most $2r$, since the paths to the colliding edge have lengths at most $r-1$ and $r$. A component of the link graph cannot contain partners. With at most four roots, they would be joined by at most three links, giving distance at most $6r<D$.
\item A link from a color to itself would give a cycle in its root ball. Two links between the same two colors would also create a cycle, using the two disjoint exploration trees and the two joining edges. The cycle is within distance $3r$ of the first root. These cases are excluded by the tree test, including loops and parallel edges.
\end{itemize}

A component on at least three of the four roots would contain a partner pair. Thus with four roots the links form a matching across the two pairs. With three roots only the two nonshared colors can be linked. In the upper bound we discard histories violating these necessary conditions.

\paragraph{An additional constraint for adjacent roots.}
With four roots and a single direct link, two frontiers each lose one third of their weight. The resulting coefficient $4/3$ in Lemma~\ref{front} alone would not suffice for the second moment near $\lambda=2$.
After round $r-1$, if the links form the required matching and at least one is direct, choose one such link by a fixed rule. Relabel the original pairs $xy,zw$ so that the chosen edge is $xz$. The triangle inequality gives
\[
 d(x,y)>D,\quad d(x,z)=1 \quad\Longrightarrow\quad d(z,y)>D-1.
\]
For the remaining rounds forbid the following contacts of colors $z,y$, in addition to the original constraints.
\begin{itemize}
\item For $D=2h+1$, forbid all their contacts in rounds $r,\ldots,h-1$, with no extra final check.
\item For $D=2h$, do the same through round $h-2$. In round $h-1$ forbid contacts only from the earlier color to the unexpanded frontier of the later one. Such contacts exhibit length $2h-1$.
\end{itemize}
At each step the extra forbidden mates belong to a different color from the original forbidden mates. This rule depends only on the history, so Lemma~\ref{like} applies. We only need the rule to be necessary for joint goodness.

If no edge is chosen, the original avoidance rule remains in force. Otherwise the proof of Lemma~\ref{front} gives the additional term
\[
 (S-S_0)/(3n)\ge (\Lambda/2)u_z u_y-o(1).
\]
Indeed the collision-free sum for these contacts, including the omitted early rounds, is $3(2^{D-1}-1)/n$ after division by $3n$. For even $D$ the final partial round contributes just $s_{h-1}^2$ before division. The three errors in Lemma~\ref{front} remain $o(1)$.

A direct link costs $1/3$ of the frontier at each endpoint. An indirect link costs at most $1/2$ in total, since at least one consumed stub has depth at least one. Each linked color retains a fraction of at least $2/3$. For two disjoint pairs, the table gives lower bounds on the coefficient of $\Lambda$ in $S/(3n)$, up to an additive $o(1)$ in the exponent.

\begin{center}
\begin{tabular}{lccc}
\hline
Early links & Original pairs & Extra pair & Total at least\\
\hline
None & $2$ & $0$ & $2$\\
One, indirect & $3/2$ & $0$ & $3/2$\\
One, direct & $4/3$ & $1/3$ & $5/3$\\
Two, both indirect & $1$ & $0$ & $1$\\
Two, at least one direct & $8/9$ & $2/9$ & $10/9$\\
\hline
\end{tabular}
\end{center}
With one direct link $xz$, $u_z=2/3$ and $u_y=1$, so the extra term contributes $1/3$. With two links all four fractions are at least $2/3$. In the rows with only indirect links, sum $u_i u_j\ge 1-(1-u_i)-(1-u_j)$ over the two original pairs.

\paragraph{Second moment.}
Let $p_4$ and $p_3$ be the joint probabilities of goodness for two pairs on four and three vertices, respectively.
On four vertices with $k$ early links, the table gives a coefficient at least $2-k/2$. By Lemma~\ref{like} and the early collision bound,
\[
 \frac{p_4}{e^{-2\Lambda}}\le 1+o(1)+
 \sum_{k=1}^2 O\!\left(n^{-k(1-2\eta)}e^{k\Lambda/2+o(1)}\right)
 =1+o(1).
\]
Here $1-2\eta>\lambda/2$. With three roots the shared color has no link. The other two lose at most $2/3$ in total, so the coefficient is at least $2-2/3$ with one link and $2$ with none. Accounting for the smaller number of triples gives
\[
 \frac{n^3p_3}{n^4e^{-2\Lambda}}
 \le O(n^{-1})+O\!\left(n^{-2+2\eta}e^{2\Lambda/3+o(1)}\right)=o(1).
\]
In both displays the total-collision tail is absorbed by the error terms.

Let $Z$ count good unordered pairs. Then
\[
 \E Z=\binom n2 p_{\rm tr}\ge (1-o(1))\binom n2 e^{-\Lambda}\to\infty.
\]
The disjoint pairs contribute at most $\binom{n}{2}^{2} p_4\le(1+o(1))(\E Z)^2$ to $\E Z^2$. Pairs sharing one vertex contribute $O(n^3p_3)=o((\E Z)^2)$, and identical pairs contribute $\E Z$. Thus $\Var Z=o((\E Z)^2)$. Chebyshev's inequality gives $\Pr(Z=0)=o(1)$. Conditioning on simplicity preserves this bound and completes the proof of Theorem~\ref{random}. \hfill$\square$

\appendix
\section{A base family at powers of seven}\label{s7}

\begin{proposition}\label{base}
For fixed rational $\beta>0$ and sufficiently large $D$ one can construct a simple connected nonbipartite cubic Ramanujan graph of order $m$ with $\log m=\beta D+O(1)$ and girth at least $(\log m)/2$ in polynomial time in $m$.
\end{proposition}
\begin{proof}
We use a quaternion construction in the tradition of Chiu~\cite{Chiu}. Reduction modulo powers of seven gives bounded ratios between successive orders and an odd closed walk at every level. We work directly with the image of the reduction map, so no formula for its order is needed.

\textbf{The order.} In the rational quaternion algebra $B$ with $u^2=-2$, $v^2=-13$, $vu=-uv$, put
\[
h=(2+u+uv)/4,\qquad \mathcal{O}=\mathbb{Z}\{1,u,h,uh\}.
\]
The identities $h^2=h-2$, $hu=u-1-uh$ show closure under multiplication. Quaternion conjugation preserves the order, with $\bar h=1-h$. The reduced norm is
\begin{equation}\label{e8}
N(x+yu+zh+tuh)
 =(x+z/2-t/2)^2+2(y+z/4+t/2)^2+13t^2/4+26z^2/16.
\end{equation}
The norm in \eqref{e8} is a positive integer on nonzero elements of $\mathcal O$, since $a\bar a\in\mathcal O\cap\Q=\Z$. A unit has norm one, forcing $t=z=y=0$ and $x=\pm1$. Thus $\mathcal{O}^\times=\{\pm1\}$.

\textbf{The tree.} Over $\mathbb{Q}_2$ the algebra is a matrix algebra. Indeed $-15\equiv1\bmod8$ has a 2-adic square root (lift an odd root modulo $2^k$ by optionally adding $2^{k-1}$ for $k\ge3$). On $\mathbb{Q}_2(u)$ use multiplication by $u$ and the operator $w\mapsto(\sqrt{-15}+u)\bar w$ for $v$. These satisfy the relations and span the full endomorphism algebra together with $1,uv$.

Write $\mathcal{O}_p=\mathcal{O}\otimes\mathbb{Z}_p$. Then $\mathcal{O}_2=\operatorname{End}_{\mathbb{Z}_2}(L)$ for some lattice $L$. In fact take the $\mathcal{O}_2$-span of any lattice. The resulting lattice is stable, and the reduced trace pairing $\operatorname{trd}(ab)$ on $\mathcal{O}$ has determinant of absolute value $13^2$ (diagonal entries $2,-4,-26,-52$ in the original basis and change of basis of absolute determinant $1/8$). Hence the inclusion into the endomorphism order has index one over $\mathbb{Z}_2$.

Use the Bruhat--Tits tree of homothety classes of 2-adic lattices~\cite{Serre}, adjacent for index-two containment of representatives. To recall the tree description, each lattice has three index-two sublattices, from the three lines modulo two. Relative to $L$ each class has a unique representative inside $L$ not contained in $2L$. In a suitable basis of $L$ it has generators $e_1,2^q e_2$ by elementary divisors. For $q>0$ exactly one index-two sublattice lies in $2L$ and after rescaling has parameter $q-1$. The other two have parameter $q+1$. This gives the unique route toward the root.

Let $\Gamma$ be the projective image of $\mathcal{O}[1/2]^\times$. The stabilizer of $[L]$ in $\Gamma$ is trivial. Indeed, for an element stabilizing $[L]$, multiplying a representative by a power of two makes it preserve $L$ bijectively. The resulting representative is a unit at $2$ and remains a unit at every odd prime. It therefore belongs to $\mathcal{O}^\times$ and represents the identity. The elements
\[
S=\{u,h,\bar h\}
\]
have norm two, so take $[L]$ to neighbors. They give distinct neighbors because for distinct $\alpha,\gamma\in S$, $\bar\alpha\gamma$ is nonzero modulo $2\mathcal{O}$ (up to signs and conjugation the products are $uh,u-uh,\bar h-2$). Thus $\alpha^{-1}\gamma$ has determinant one but is not integral at 2, so cannot stabilize $[L]$. The set is inverse closed projectively. Following paths from $[L]$ shows that the subgroup generated by $S$ acts transitively. Since the stabilizer of $[L]$ is trivial, this subgroup equals $\Gamma$ and the tree is its Cayley graph.

\textbf{Finite graphs.} Let $H_j$ be the Cayley graph of the image of $\Gamma$ in $(\mathcal{O}/7^j\mathcal{O})^\times$ modulo scalar units, with generators $S$, for $j\ge1$. The reduction is well defined because $2$ is invertible modulo $7^j$ and scalar units reduce to scalar units. Write $\Gamma_j$ for the kernel of this projective reduction. A nonempty reduced word of length $d$ in the kernel is nonscalar over $\mathbb{Q}$ by the tree description. Its integral product has norm $2^d$ and $y,z,t$ in \eqref{e8} are multiples of $7^j$, at least one nonzero. If $t$ or $z$ is nonzero use the last two squares, and otherwise use $2y^2$. Thus
\[
2^d\ge7^{2j},\qquad g(H_j)\ge 2j\log 7.
\]
In particular there are no loops or identifications of generators. The graphs are simple, connected and cubic.

Put $w=2h-1$. Since $w^2=-7$, we have $(2h)^i=(1+w)^i\equiv1+iw\pmod{7\mathcal O}$. The reduction of $w$ is nonscalar, so $h$ has projective order seven modulo seven. From level $j+1$ to level $j$, a representative of an element in the kernel of reduction can be scaled to the form $1+7^j z$ with $z\in\mathcal O/7\mathcal O$. Multiplication of such representatives corresponds to addition of $z$ modulo seven, since $2j\ge j+1$. The kernel is therefore a subgroup of a quotient of the additive group $\mathcal O/7\mathcal O$, a group of order $7^4$. The projective order of $h$ remains odd at every level. Its powers give an odd closed walk, proving nonbipartiteness.

\textbf{Spectral justification.} We use the arithmetic Ramanujan theorem in the form given by Lubotzky~\cite[Theorem 1.3.1 and Corollary 1.3.2]{Lub}. For an arithmetic lattice of the indicated type in $\operatorname{PGL}_2(\mathbb{Q}_2)$, a principal congruence quotient of the tree is Ramanujan. Here is the verification of the congruence condition.

Use the faithful conjugation representation of the projective group of $B^\times$ on $B$. Let $\mathcal L$ consist of rational projective elements preserving $\mathcal{O}[1/2]$ by conjugation. This is the group of $\mathbb{Z}[1/2]$-points in that representation, with compact real factor by definiteness and split factor at 2 as above. Its projection is therefore an arithmetic lattice of the required type. It contains $\Gamma$. We claim
\[
\mathcal L(13\cdot7^j)\subseteq\Gamma_j,
\]
where $\mathcal L(N)$ is the kernel of the action by conjugation on $\mathcal O[1/2]/N\mathcal O[1/2]$.

Choose a primitive integral representative $a\in\mathcal{O}$ of an element of $\mathcal L(13\cdot7^j)$ by clearing denominators and dividing by the common divisor of its coordinates. At every odd prime $p$ we have $a\mathcal{O}_p=\mathcal{O}_p a$. For $p\ne13$ the reduction is a simple matrix algebra. Indeed $1,u,v,uv$ remain a basis at odd primes. If $-2$ is a square modulo $p$, use diagonal $u$ with opposite eigenvalues and antidiagonal $v$ with entries $1,-13$. Otherwise use the quadratic field and the same multiplication and conjugation construction as at 2, using surjectivity of the finite field norm onto nonzero scalars. The equal right and left ideals modulo $p$ form a nonzero two-sided ideal by primitivity, so the reduction of $a$ is a unit.

At 13 the congruence, multiplied on the right by $a$, gives $aw=wa$ modulo 13 for every $w$. The center is scalar even here. Commuting with $u$ kills the $v,uv$ coefficients because 2 is invertible, and commuting with $v$ then kills the $u$ coefficient. Thus $a$ is a nonzero scalar modulo 13. We have proved $a$ is a unit locally at every odd prime (invertibility lifts by the determinant of left multiplication), hence $a\in\mathcal{O}[1/2]^\times$. The same commutator calculation modulo $7^j$ makes it a scalar unit there, as claimed.

The principal congruence quotient therefore covers $H_j=\Gamma_j\backslash T_3$, where $T_3$ is the cubic tree. Both actions are free on vertices. Since the three generator images are distinct and nonidentity, all neighbors remain distinct and different from the vertex even in the quotient by the larger subgroup. Thus neither action inverts edges and the quotient maps are locally bijective. Pulling back eigenfunctions gives the Ramanujan bound for $H_j$. Nonbipartiteness excludes $-3$.

\textbf{Choosing the size.} With $m_j=|V(H_j)|$, we have $m_j\le7^{4j}$ and $m_{j+1}\le7^4m_j$. Girth tends to infinity, so $m_j$ tends to infinity. At the first level with $m_j\ge2^{\beta D}$ we obtain
\[
\log m_j=\beta D+O(1),\qquad g(H_j)\ge\tfrac12\log m_j.
\]
One can generate each image by following the three generators from the identity, normalizing each product by its first unit coordinate. This takes polynomial time in the output size, since there are at most $O(D)$ levels by the tree ball bound $m_j\ge 2^{\lfloor(g(H_j)-1)/2\rfloor}$. For rational $\beta$ the size test uses integer powers. More explicitly, if $\beta=p/q$, compare $m_j^q$ with $2^{pD}$. Each residue needs $O(j)$ bits, each level has at most the final number of vertices, and a dictionary of normalized representatives suffices for the three right multiplications at each vertex.
\end{proof}

\ifUseHyperref\phantomsection\fi

\end{document}